\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,needspace}
\usepackage[margin=25mm]{geometry}
\usepackage{xcolor}
\definecolor{navy}{HTML}{174968}
\usepackage[unicode,colorlinks,allcolors=navy,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Fixed-Sample Approximation, Stopping Tails, and Truncation in Bernoulli Factories},
 pdfauthor={Etsuo Kato},pdfkeywords={Bernoulli factory, minimax approximation, Bernstein coefficients, stopping time}}
\newcounter{result}[section]
\renewcommand{\theresult}{\thesection.\arabic{result}}
\newcommand{\result}[2]{\Needspace{6\baselineskip}\refstepcounter{result}\label{#2}\textbf{#1~\theresult.}}
\begin{document}
\begin{center}
{\Large\bfseries Fixed-Sample Approximation, Stopping Tails,\\[3pt] and Truncation in Bernoulli Factories}\\[8pt]
Etsuo Kato\\[2pt] 3 January 2027
\end{center}
\textbf{Abstract.} For a rational Bernoulli factory near a fair input coin, the fixed-sample minimax error decays strictly faster than the best stopping tail. Truncation with a fixed bit has the tail exponent, whereas every interior default bias permits one exact factory to attain the minimax error at all sufficiently large cutoffs. We characterize the default biases for which one factory attains the minimax error at every cutoff, including zero. Choosing the input count independently narrows this interval at both ends. As the input interval shrinks, the admissible ranges approach \([1/10,5/6]\) with adaptive stopping and \([1/8,5/6]\) with independent counts. For analytic targets of finite Taylor radius satisfying a strict summability condition, interior defaults have logarithmic slope one while fixed-bit exponents stay bounded.


\section{Three optimization problems}\label{sec:1}

Let \(I\subset(0,1)\) be a nondegenerate compact interval. We observe independent Bernoulli\((p)\) inputs, \(p\in I\). Independent auxiliary randomness is free throughout. We use \(\mathbb P_p,\mathbb E_p\) for the joint law and expectation of inputs and auxiliary randomness. A rule using \(n\) inputs has success function in \[
\mathcal B_n=\left\{\sum_{k=0}^n \lambda_k\binom nk p^k(1-p)^{n-k}:0\le \lambda_k\le1\right\}.
\] Indeed, conditional on the count \(k\), the input word is uniform. Conversely one can return a bit with conditional mean \(\lambda_k\). A rule using fewer inputs can ignore the rest. For \(f:I\to[0,1]\) define \begin{equation}
e_n=\min_{P\in\mathcal B_n}\|P-f\|_{\infty,I},\qquad
L=\liminf_{n\to\infty}-n^{-1}\log e_n . \label{eq:1}
\end{equation} The minimum exists by compactness. All logarithms are natural and \(-\log 0=+\infty\).

An exact factory \(A\) stops almost surely and returns a bit \(Y\) with mean \(f(p)\) for every \(p\in I\). Its stopping time \(\tau\) counts only inputs and may be zero. For a nonnegative sequence \(\mathbf b\) write \(\gamma(\mathbf b)=\liminf_{n\to\infty}-n^{-1}\log b_n\). Define \begin{equation}
t_n(A)=\sup_{p\in I}\mathbb P_p(\tau>n),\qquad S=\sup_A\gamma(t(A)). \label{eq:2}
\end{equation} At cutoff \(n\), keep \(Y\) if \(\tau\le n\) and otherwise use an independent bit of fixed mean \(d\in[0,1]\). The uniform error and its optimal exponent are \begin{equation}
h_n(A,d)=\sup_{p\in I}|\mathbb E_p[(Y-d)\mathbf1_{\{\tau>n\}}]|,\qquad
F_d=\sup_A\gamma(h(A,d)). \label{eq:3}
\end{equation} Thus \(e_n\le h_n(A,d)\le t_n(A)\) and \(S\le F_d\le L\). The first inequality uses feasibility of the truncated rule. The second can be very loose because the two possible signs of \(Y-d\) allow cancellation.

\result{Theorem}{res:1.1} Let \(0<r\le1/10\), \(I=[1/2-r,1/2+r]\), and put \[
f(p)=\frac14+\frac1{4(2-p)},\qquad a=\frac3{2r},\qquad q=a-\sqrt{a^2-1}.
\] For every integer \(n\ge0\), \begin{equation}
e_n=\frac{q^n}{4r(a^2-1)},\qquad
F_0=F_1=S=\log\frac{2}{1/2+r}<L=\log(1/q). \label{eq:4}
\end{equation} For every \(0<d<1\), \(F_d=L\) and a single exact factory achieves \(h_n(A,d)=e_n\) for all sufficiently large \(n\). Put \[
D=\frac1{4r\sqrt{a^2-1}},\qquad E_n=\frac{q^n}{4r(a^2-1)},\qquad \varepsilon=qE_0,\qquad P_0=\tfrac14+D+\varepsilon .
\] A single exact factory achieves equality at \textbf{every} cutoff \(n\ge0\) if and only if \begin{equation}
d_-=\tfrac1{10}+\tfrac45\varepsilon\left(1+\frac1{4D}\right)
\ \le d\le\ d_+=2P_0. \label{eq:5}
\end{equation} Here \(0.1<d_-<0.101\) and \(5/6<d_+<0.835\) uniformly for the stated radii.

As \(r\downarrow0\), \(S\to\log4\) while \(L=\log(3/r)+o(1)\). The proof begins in Section~\ref{sec:2} and ends in Section~\ref{sec:3.3}. Proposition~\ref{res:3.2} shows that choosing the count independently excludes both endpoints of \eqref{eq:5} and raises the limiting lower endpoint from \(1/10\) to \(1/8\). The endpoint tests use finite-word probabilities at input biases zero and one, although exact simulation is required only on \(I\).

\Needspace{3\baselineskip}\textbf{Related work.} Nacu and Peres~\cite[Proposition~20]{nacu} deduce analyticity from exponential stopping tails by bounding the complex extensions of nonnegative stopping polynomials. We retain the full intersection of the two disks in that estimate to locate the critical pole. Morina et al.~\cite{morina} treat rational simulation more generally. Long~\cite{long-tail} optimizes tails without auxiliary randomness,~\cite[Proposition~2.3]{long-moments} relates summable weighted tails to approximation on the full interval, and~\cite{long-positive} studies nested decisions and polynomial and rational approximation. Here the interval is local and the same randomization is available in all three problems.

The reciprocal approximation formula is classical~\cite{kraus,meinardus}. Koskela et al.~\cite{koskela} use independent sample sizes in randomized telescoping, and Nacu and Peres~\cite{nacu} establish exponential tails for analytic targets on closed subintervals with values strictly between zero and one. For continuous targets taking values in \((0,1)\) on the closed probability simplex, Taylor~\cite[Theorem~1.1]{taylor} shows that choosing the count in advance preserves every attainable exponent for uniform power-law decay of the query tail. Proposition~\ref{res:3.2} shows that the same restriction narrows the range of default biases giving minimax error at every cutoff on our local interval.

\section{Implementing the minimax polynomial}\label{sec:2}

Set \(x=(p-1/2)/r\). Since \(0<q<1\) and \(2a=q+q^{-1}\), summing the geometric series with \(x=\cos t\) and \(T_k(x)=\cos(kt)\) gives \[
f=\tfrac14+D+2D\sum_{k\ge1}q^kT_k(x),\qquad
P_n=\tfrac14+D+2D\sum_{k=1}^n q^kT_k(x)+qE_nT_n(x).
\] Here \(P_0=\tfrac14+D+qE_0\). For \(z=e^{it}\) we have \begin{equation}
f-P_n=E_n\operatorname{Re}\left[z^n\frac{z-q}{1-qz}\right]. \label{eq:6}
\end{equation} Indeed the fraction equals \(-q+(1-q^2)\sum_{j\ge1}q^{j-1}z^j\) and \(E_n(1-q^2)=2Dq^{n+1}\). The bracket has modulus one. Its continuous phase increases from \(0\) to \((n+1)\pi\) on \(0\le t\le\pi\), since the fraction maps the upper semicircle onto itself and the phase derivative of the bracket is \(n+(1-q^2)/|1-qz|^2\). Hence there are \(n+2\) alternating extrema. Any strict improvement would differ from \(P_n\) by a polynomial of degree at most \(n\) having at least \(n+1\) distinct zeros.

\result{Lemma}{res:2.1} Write \(\|P\|_{B,j}\) for the largest absolute Bernstein coefficient in \(p\) at degree \(j\ge\deg P\). For \(Q_j=P_j-P_{j-1}\), \begin{equation}
0.41<P_0<0.42,\qquad V=\sum_{j\ge1}\|Q_j\|_{B,j}<0.086. \label{eq:7}
\end{equation} In particular all degree-\(n\) coefficients of \(P_n\) lie in \([0.32,0.51]\).

\Needspace{3\baselineskip}\textbf{Proof.} Degree elevation contracts the norm. The norm of a product at the sum of the degrees is at most the product of the norms. Indeed, conditional on the total count in two independent blocks, the new coefficient averages products of the two block coefficients. A constant second factor gives elevation. As \(\|x\|_{B,1}=1/(2r)\), the recurrence \(T_{k+1}=2xT_k-T_{k-1}\) gives \[
\|T_k(x)\|_{B,k}\le b^k,\qquad b=(1+\sqrt{1+4r^2})/(2r),\qquad b^2=b/r+1.
\] Write \(u=qb=(1+\sqrt{1+4r^2})/(3+2\sqrt{9/4-r^2})\). The quantities \(u,q,D,E_0\) increase with \(r\). At \(r=1/10\) they are respectively below \(0.3371,0.0334,0.1671,0.0112\). Also \(D\ge1/6\). These bounds give the assertion on \(P_0\). To retain the smaller initial norm, set \(m_k=q^k\|T_k(x)\|_{B,k}\) and \(M_*=\sum_{k\ge1}m_k\), finite since \(m_k\le u^k\). We have \(m_0=1\), \(m_1=q/(2r)\) and \(m_{k+1}\le(q/r)m_k+q^2m_{k-1}\) for \(k\ge1\). Summing and using \(q/r=1/(3/2+\sqrt{9/4-r^2})<0.334\) gives \[
M_*\le\frac{q/(2r)+q^2}{1-q/r-q^2}<0.253.
\] Subtracting consecutive polynomials and elevating the last term yields \begin{equation}
\|Q_j\|_{B,j}\le 2Dm_j+qE_0(m_j+m_{j-1}),\quad
V\le 2DM_*+qE_0(1+2M_*)<0.086. \label{eq:8}
\end{equation} Elevating the increments in \(P_n=P_0+\sum_{j=1}^n Q_j\) proves the coefficient bounds. Together with \eqref{eq:6} this proves \(e_n=E_n\). \(\square\)

\Needspace{3\baselineskip}\textbf{Two indistinguishable priors.} At the ordered alternation points \(\xi_0<\cdots<\xi_{n+1}\) take weights \(\chi_j\) proportional to \(1/\prod_{i\ne j}(\xi_j-\xi_i)\), normalized by \(\sum_j|\chi_j|=1\). Lagrange interpolation at degree \(n+1\) gives \(\sum_j\chi_jP(\xi_j)=0\) for every polynomial of degree at most \(n\), by comparing leading coefficients. Doubling the positive and negative parts gives two probability measures with identical laws on \(n\) inputs, since every word probability has degree at most \(n\). Their target means differ in absolute value by \[
2\left|\sum_j\chi_j f(\xi_j)\right|=2\left|\sum_j\chi_j(f-P_n)(\xi_j)\right|=2E_n.
\] The last equality uses alternating signs. Every rule has the same mean under the two priors, so at least one absolute mean error is at least \(E_n\).

\Needspace{3\baselineskip}\textbf{Uniqueness.} For any other minimizer of degree at most \(n\), its difference from \(P_n\) has alternating weak signs at the extremal points. The weights above annihilate this difference and give all weighted terms the same weak sign. Hence the difference vanishes at all \(n+2\) points and is identically zero.

\section{Stopping tails and default bits}\label{sec:3}

With probability \(1/4\) return one, with probability \(1/2\) return zero, and otherwise enter a loop. Toss a fair auxiliary coin. On heads return one. On tails use an input, returning zero on failure and repeating on success. The loop success probability satisfies \(\ell=1/2+p\ell/2\), hence \(\ell=1/(2-p)\). The probability of using more than \(n\) inputs is \((p/2)^n/8\), giving \(S\ge\log(2/p_*)\) for \(p_*=1/2+r\).

\Needspace{3\baselineskip}\textbf{The converse for fixed bits.} Fix \(d=0\) or \(1\) and put \(H_j(p)=\mathbb P_p(\tau=j,Y=1-d)\). Each word of length \(j\) contributes its probability times a nonnegative weight independent of \(p\). Thus at any \(v\in I\), \begin{equation}
|H_j(z)|\le H_j(v)R_v(z)^j,\qquad
R_v(z)=\max\{|z|/v,|1-z|/(1-v)\}. \label{eq:9}
\end{equation} For \(j\ge1\) we have \(H_j(v)\le h_{j-1}(A,d)\) because all the omitted contributions have the same sign. If some factory had error exponent greater than \(\log(2/p_*)\), choose \(s\) strictly between the two. Then \(H_j(p_*)\le C_s e^{-sj}\) for all \(j\). By \eqref{eq:9}, \(G=\sum_jH_j\) converges locally uniformly in the convex lens \(R_{p_*}(z)<e^s\). This lens contains \(I\), where \(R_{p_*}\le3/2<2/p_*<e^s\), and contains \(2\), since \(p_*<2/3\) gives \(R_{p_*}(2)=2/p_*\).

On \(I\) the function \(W=G\) for \(d=0\) or \(W=1-G\) for \(d=1\) equals \(f\). The identity theorem extends \((2-z)(W(z)-1/4)=1/4\) throughout the lens, impossible at \(2\). Thus \(F_0,F_1\le\log(2/p_*)\). Since \(S\le F_d\), both equal \(S\). Finally \(1/q>a\ge15>2/p_*\).

\Needspace{3\baselineskip}\textbf{Randomized defaults.} Fix \(0<d<1\) and let \(\delta=\min(d,1-d)\). Choose an integer \(N\ge0\) so that \[
\beta_j=\|Q_j\|_{B,j}/\delta\quad(j>N),\qquad
w=\sum_{j>N}\beta_j<0.2 .
\] Such an \(N\) exists by \eqref{eq:8}. Draw the input count independently, assigning probability \(1-w\) to \(N\) and \(\beta_j\) to each \(j>N\). Given \(k\) heads at the chosen count, return one with probability \[
\frac{c_{N,k}-dw}{1-w}\quad\text{at }N,\qquad
d+\frac{q_{j,k}}{\beta_j}\quad\text{at }j>N,
\] where \(c_{N,k}\) and \(q_{j,k}\) are the degree-\(N\) and degree-\(j\) coefficients of \(P_N\) and \(Q_j\), respectively. Omit zero-mass branches. The first probability lies in \([0,1]\) by Lemma~\ref{res:2.1} and \(w<0.2\), and the second by the definition of \(\delta\). At cutoff \(n\ge N\) the success probability is \begin{equation}
P_N-dw+\sum_{j=N+1}^n(d\beta_j+Q_j)+d\sum_{j>n}\beta_j=P_n. \label{eq:10}
\end{equation} The count is finite almost surely, so taking limits proves exactness. By \eqref{eq:8} and \(m_j\le u^j\), the tail is \(O(u^n)\). The faster rate in \eqref{eq:10} results from cancellation.

\Needspace{3\baselineskip}\textbf{An independent count for central biases.} For \(N=0\) the construction needs only \(w=V/\delta<1\) and \(dw\le P_0\le1-(1-d)w\). If \(0.13\le d\le0.82\), then \(w<0.086/0.13<1\) and \[
dw<0.086\frac{0.82}{0.18}<0.41,\qquad
(1-d)w<0.086\frac{0.87}{0.13}<0.58.
\] Thus \eqref{eq:7} gives equality at all cutoffs for \(0.13\le d\le0.82\). Sections~\ref{sec:3.1}--\ref{sec:3.3} identify the full interval using input-dependent stopping near its ends. Section~\ref{sec:3.4} shows why this dependence is necessary there.

\subsection{Necessary bounds from the two constant input sequences}\label{sec:3.1}

If all cutoffs are optimal, uniqueness in Section~\ref{sec:2} identifies each truncated success polynomial with \(P_n\). These are polynomial identities on \([0,1]\) since they hold on \(I\). In particular, for \(j\ge1\), \begin{equation}
Q_j(p)=(1-d)\mathbb P_p(\tau=j,Y=1)-d\mathbb P_p(\tau=j,Y=0). \label{eq:11}
\end{equation} No termination assumption at \(p=0,1\) is needed. Write \(\pi=\mathbb P(\tau\ge1)\), independent of \(p\). The two stopping probabilities at zero inputs are \(P_0-d\pi\) and \(1-P_0-(1-d)\pi\). Thus \begin{equation}
d\pi\le P_0,\qquad (1-d)\pi\le1-P_0. \label{eq:12}
\end{equation}

Put \(X=1/(2r)\), \(a_j=q^jT_j(X)\) and \(a_0=1\). By parity, \[
Q_j(1)=(2D+\varepsilon)a_j-\varepsilon a_{j-1},\qquad
Q_j(0)=(-1)^j[(2D+\varepsilon)a_j+\varepsilon a_{j-1}].
\] Since \(T_j(X)=\cosh(j\operatorname{arcosh} X)\), \(a_j/a_{j-1}\ge qX\ge1/6\). Thus \(Q_j(1)>0\) by \(D\ge1/6\) and \(\varepsilon<0.000375\). Both endpoint series converge to the target values: the generating function \(1+2\sum_{j\ge1}q^jT_j(x)=(1-q^2)/(1-2qx+q^2)\) holds at \(x=\pm X\) since \(q(X+\sqrt{X^2-1})<1\), and \(\varepsilon q^nT_n(x)\to0\).

At \(p=1\), summing \eqref{eq:11} gives \(1/2-P_0\le(1-d)\pi\). Together with \eqref{eq:12} this gives \(d\le2P_0\). At \(p=0\) define \[
\Sigma_{\rm o}=\sum_{j\ {\rm odd}}|Q_j(0)|,\qquad \Sigma_{\rm e}=\sum_{j\ge2,\ j\ {\rm even}}|Q_j(0)|.
\] Here and below odd indices start at one. Since \(\Sigma_{\rm e}-\Sigma_{\rm o}=3/8-P_0\) and \(\sum_{j\ge1}a_j=(1/4-D)/(2D)\) by evaluation at \(p=1\), \[
\Sigma_{\rm o}+\Sigma_{\rm e}=(2D+2\varepsilon)\sum_{j\ge1}a_j+\varepsilon
=\tfrac14-D+\frac{\varepsilon}{4D}.
\] The two fixed bits are already excluded by \eqref{eq:4}. For \(0<d<1\), \eqref{eq:11} requires at least \(\Sigma_{\rm o}/d+\Sigma_{\rm e}/(1-d)\) total stopping mass after time zero on this sequence. By \eqref{eq:12}, \[
\Sigma_{\rm o}/d+\Sigma_{\rm e}/(1-d)\le \pi\le(1-P_0)/(1-d),
\] so \(d\ge\Sigma_{\rm o}/(1-P_0+\Sigma_{\rm o}-\Sigma_{\rm e})\). The denominator is \(5/8\), and subtraction gives \[
\Sigma_{\rm o}=\tfrac12[(\Sigma_{\rm o}+\Sigma_{\rm e})-(\Sigma_{\rm e}-\Sigma_{\rm o})]
=\tfrac1{16}+\tfrac{\varepsilon}{2}\left(1+\tfrac1{4D}\right).
\] Thus \(d\ge8\Sigma_{\rm o}/5=d_-\). The numerical bounds in Theorem~\ref{res:1.1} follow from \(1/6<D<0.1671\) and \(0<\varepsilon<0.000375\).

\subsection{Constructing a factory with prescribed survival probabilities}\label{sec:3.2}

The following construction uses the count compatibility principle of Nacu and Peres~\cite[Proposition~3]{nacu}. Here auxiliary randomness permits fractional stopping masses. We choose affine survival probabilities to preserve each prescribed cutoff mean.

For this subsection let \(P_n\) be any real polynomials of degree at most \(n\) with \(P_0\in[0,1]\) and \(P_n\to f\) pointwise on \(I\). Set \(Q_j=P_j-P_{j-1}\). Write \(q_{j,k}\) for the degree-\(j\) Bernstein coefficients of \(Q_j\). For \(0<d<1\) we measure probability in units scaled by a factor \(\omega>0\). If the scaled probability of stopping at a count is \(\beta\), it can realize increment \(q_{j,k}\) exactly when \begin{equation}
\beta\ge c_{j,k}:=\omega\max\{q_{j,k}/(1-d),-q_{j,k}/d\}. \label{eq:13}
\end{equation} Indeed the two scaled masses for returning one and zero are \(d\beta+\omega q_{j,k}\) and \((1-d)\beta-\omega q_{j,k}\). All these quantities are conditional on \(k\) heads in the first \(j\) inputs, with the input stream continued conceptually after stopping.

\result{Lemma}{res:3.1} Fix \(0<d<1\) and \(\omega>0\). Choose one of the two constant input sequences as reference. Write \(y\) for the fraction of inputs differing from it, and \(\kappa_j\) for \(c_{j,k}\) at \(y=0\). Suppose \eqref{eq:12} holds with \(0\le \pi\le1\). For \(j\ge2\) let \(\Lambda_j(y)\) be nonnegative affine functions majorizing \(c_{j,k}\) at every corresponding grid point, with \(\sum_{j\ge2}\|\Lambda_j\|_\infty<\infty\) on \([0,1]\). If \begin{equation}
c_{1,k}+\sum_{j\ge2}\Lambda_j(y)\le\omega \pi\qquad(y=0,1), \label{eq:14}
\end{equation} there is one exact factory realizing every \(P_n\).

\Needspace{3\baselineskip}\textbf{Proof.} Stop at zero with the two probabilities preceding \eqref{eq:12}. For \(n\ge1\) prescribe scaled survival after \(n\) inputs, conditional on the count, as \(\Gamma_n(y)=\sum_{j>n}\Lambda_j(y)\). At time one take \(\beta=\omega \pi-\Gamma_1(y)\) in \eqref{eq:13}. For \(j\ge2\), condition on exactly \(i\) deviations among the first \(j\) inputs, before conditioning on survival. By exchangeability the last input is a deviation with probability \(i/j\). Given the previous count, this input is independent of all earlier decisions. Hence the scaled probability of reaching decision \(j\) is \[
\frac{i}{j}\Gamma_{j-1}\!\left(\frac{i-1}{j-1}\right)
+\frac{j-i}{j}\Gamma_{j-1}\!\left(\frac{i}{j-1}\right)
=\Gamma_{j-1}(i/j).
\] Omit a zero-weight term at either endpoint. The equality uses affinity. The scaled stopping mass is therefore \(\Gamma_{j-1}(y)-\Gamma_j(y)=\Lambda_j(y)\) for \(y=i/j\).

On surviving paths, divide the two prescribed stopping masses by the available scaled mass and continue with the remaining probability. If this denominator vanishes, the state is unreachable. This implements the conditional masses by induction, even though the surviving words need not be uniform. Equation \eqref{eq:11} now holds coefficient by coefficient, so the cutoff means telescope from \(P_0\) to \(P_n\). The survival probabilities vanish uniformly since \(\|\Gamma_n\|_\infty\to0\). As \(P_n\to f\) on \(I\), the factory is exact. \(\square\)

\Needspace{3\baselineskip}\textbf{Choice of majorants.} In both applications \(c_{j,k}\le \mathcal{A}_j\) for explicit bounds \(\mathcal{A}_j\). Use \[
\Lambda_j(y)=\kappa_j+jy(\mathcal{A}_j-\kappa_j),\qquad j\ge2.
\] At every nonreference count \(jy\ge1\), so this suffices. For \eqref{eq:14} it remains to check \begin{equation}
\sum_{j\ge1} \kappa_j\le\omega \pi,\qquad
\sum_{j\ge2}j(\mathcal{A}_j-\kappa_j)\le \kappa_1-c_{1,\mathrm{opp}}, \label{eq:15}
\end{equation} where the last subscript denotes the opposite first input. The first bound gives \eqref{eq:14} at \(y=0\). At \(y=1\) the extra cost from later decisions is at most the saving at the first decision by the second bound, so the two bounds together give \eqref{eq:14}.

\subsection{Verification at both ends of the interval}\label{sec:3.3}

\Needspace{3\baselineskip}\textbf{Uniform estimates.} Put \(b_0=0.338\) and \(l=0.329\). For \(j\ge2\), \begin{equation}
\|Q_j\|_{B,j}\le \mathcal{A}_j:=0.168 b_0^j,\qquad a_j\ge l^j/2. \label{eq:16}
\end{equation} Indeed \(m_1<0.167\) and \(m_2\le0.334(0.167)+0.0334^2<b_0^2/2\). The recurrence in Lemma~\ref{res:2.1} gives \(m_j\le b_0^j/2\) for \(j\ge1\) since \(0.334 b_0+0.0334^2<b_0^2\). Now use \eqref{eq:8} and \((0.3342+0.000375(1+1/b_0))/2<0.168\). The other bound follows from \(q(X+\sqrt{X^2-1})\ge(1+\sqrt{0.96})/6>l\). At degree one, \(a_1=q/(2r)\) gives \[
|Q_1(0)|\ge1/18,\quad Q_1(1)\ge1/18-0.000375,\quad \|Q_1\|_{B,1}<0.057.
\]

\textbf{Lower end, \(d_-\le d\le0.13\).} Use the all-zero reference, \(\omega=d\) and \(\pi=(1-P_0)/(1-d)\). Since \(d<P_0\), \eqref{eq:12} holds and \(\pi\le1\). Write \(t=d/(1-d)\), so \(0.1<t<0.15\). The costs are the negative magnitudes and \(t\) times the positive magnitudes, hence are bounded by \eqref{eq:16} at degrees at least two. The first inequality of \eqref{eq:15} is \(\Sigma_{\rm o}+t\Sigma_{\rm e}\le t(1-P_0)\), equivalent to \(d\ge d_-\). For the second, \(\kappa_j\ge l^j/6\) for odd \(j\) and \(\kappa_j\ge0.1l^j/6\) for even \(j\). Write \(J(x)=\sum_{j\ge2}jx^j=x/(1-x)^2-x\). Then \[
\sum_{j\ge2}j(\mathcal{A}_j-\kappa_j)
\le 0.168J(b_0)-\frac{0.55J(l)-0.45J(-l)}6
<0.04667.
\] This is below \(\kappa_1-c_{1,\mathrm{opp}}\ge1/18-0.15(0.057)>0.04700\).

\textbf{Upper end, \(0.82\le d\le d_+\).} Use the all-one reference, \(\omega=1-d\) and \(\pi=P_0/d\). Here \(d>P_0\), so \eqref{eq:12} holds and \(\pi\le1\). Positive increments cost their magnitude and negative ones cost \((1-d)/d<0.22\) times their magnitude. The first inequality of \eqref{eq:15} is \(1/2-P_0\le(1-d)P_0/d\), equivalent to \(d\le d_+\). Since \(a_1\le6a_2\) and \(a_2\ge l^2/2\), \[
\kappa_2=Q_2(1)\ge(1/3-5\varepsilon)a_2>0.0178.
\] Consequently the left side of the second inequality in \eqref{eq:15} is at most \(0.168J(b_0)-2(0.0178)<0.038\), whereas its right side is at least \(1/18-0.000375-0.22(0.057)>0.042\). In both cases summability follows from \eqref{eq:16}. This proves \eqref{eq:5} and completes Theorem~\ref{res:1.1}. \(\square\)

\Needspace{3\baselineskip}\textbf{Example.} At \(r=1/10\) the interval in \eqref{eq:5} is approximately \([0.100744,0.834821]\). A default bias of \(0.10\) therefore achieves the optimal exponent and eventual equality, but no exact factory with this default can be minimax at every cutoff.

\subsection{When the number of inputs is chosen independently}\label{sec:3.4}

Return to the minimizers of Theorem~\ref{res:1.1}. Let \(\mathcal D_r\) consist of the biases \(d\in(0,1)\) for which a single exact factory achieves \(e_n\) for every \(n\ge0\) with a count chosen independently of the input stream. The fixed bits are excluded by \eqref{eq:4}. Output randomization may still depend on the observed word.

\result{Proposition}{res:3.2} For \(0<d<1\) define \[
\beta^{\ast}_j(d)=\max_{0\le k\le j}\max\{q_{j,k}/(1-d),-q_{j,k}/d\},
\qquad \mathcal M_r(d)=\sum_{j\ge1}\beta^{\ast}_j(d).
\] Then \begin{equation}
d\in\mathcal D_r\quad\Longleftrightarrow\quad
d\,\mathcal M_r(d)\le P_0,\qquad (1-d)\mathcal M_r(d)\le1-P_0. \label{eq:17}
\end{equation} The set \(\mathcal D_r=[\underline d_r,\overline d_r]\) satisfies \[
d_-<\underline d_r\le0.13<0.82\le\overline d_r<d_+,\qquad
\lim_{r\downarrow0}(\underline d_r,\overline d_r)=(1/8,5/6).
\]

\Needspace{3\baselineskip}\textbf{Proof.} Independence forces the mass stopping at \(j\) conditional on any count \(k\) to equal \(\mathbb P(\tau=j)\). By uniqueness of the cutoff polynomials and their Bernstein coefficients, \eqref{eq:13} with \(\omega=1\) bounds this mass below by \(\beta^{\ast}_j(d)\). Summing and applying \eqref{eq:12} proves necessity. Conversely assign mass \(\beta^{\ast}_j(d)\) to each \(j\ge1\). The two inequalities imply \(\mathcal M_r(d)\le1\) by addition. At time zero use the two masses preceding \eqref{eq:12} with \(\pi=\mathcal M_r(d)\). At each positive-mass branch with \(j\ge1\) return one with probability \(d+q_{j,k}/\beta^{\ast}_j(d)\). This is feasible by the definition of \(\beta^{\ast}_j(d)\). In \eqref{eq:10} take \(N=0\), replace \(\beta_j\) by \(\beta^{\ast}_j(d)\) and \(w\) by \(\mathcal M_r(d)\). The cutoff mean is then \(P_n\) for every \(n\), and its limit is \(f\).

For \(d\) in a compact subinterval of \((0,1)\), \(\beta^{\ast}_j(d)\le\|Q_j\|_{B,j}/\min(d,1-d)\) gives uniform convergence by \eqref{eq:7}. Put \(q_j^\pm=\max_k\max\{\pm q_{j,k},0\}\). The identities \[
d \beta^{\ast}_j(d)=\max\left\{\frac{d}{1-d}q_j^+,q_j^-\right\},\qquad
(1-d)\beta^{\ast}_j(d)=\max\left\{q_j^+,\frac{1-d}{d}q_j^-\right\}
\] show that \(d\,\mathcal M_r(d)\) is nondecreasing and \((1-d)\mathcal M_r(d)\) is nonincreasing. Thus \eqref{eq:17} cuts out a closed interval inside \([d_-,d_+]\) containing \([0.13,0.82]\).

\Needspace{3\baselineskip}\textbf{Strict separation.} At \(d=d_+\) the all-one input sequence requires the full mass \(P_0/d\) because \(\sum_{j\ge1}Q_j(1)/(1-d)=P_0/d\). But \(Q_2(0)-Q_2(1)=2\varepsilon a_1>0\), so \(\beta^{\ast}_2(d)>Q_2(1)/(1-d)\). Since \(\beta^{\ast}_j(d)\ge Q_j(1)/(1-d)\) at every other degree, summation gives \(d_+ \mathcal M_r(d_+)>P_0\).

At \(d=d_-\) the all-zero sequence requires the full mass \((1-P_0)/(1-d)\) by Section~\ref{sec:3.1}. Yet the middle coefficient of \(Q_2\) is \[
q_{2,1}=-(2D+\varepsilon)q^2(1+1/(2r^2))\le-1/54,
\] since \(x^2\) has middle coefficient \(-1/(4r^2)\) and \(q/r\ge1/3\). As \(d_-<0.101\) and \(0<Q_2(0)<0.020\) by \eqref{eq:16}, \(-q_{2,1}/d_->Q_2(0)/(1-d_-)\). At every other degree \(\beta^{\ast}_j(d_-)\) is at least the corresponding mass required on the all-zero sequence. Consequently \((1-d_-)\mathcal M_r(d_-)>1-P_0\). Both endpoints violate \eqref{eq:17}.

\Needspace{3\baselineskip}\textbf{Limiting interval.} For fixed \(j\ge1\), the leading coefficient \(2^{j-1}\) of \(T_j\) and \(q/r\to1/3\) give coefficientwise convergence \[
Q_j(p)\longrightarrow \frac{(2p-1)^j}{6\cdot3^j}.
\] Indeed the lower powers vanish after multiplication by \(q^j\), and the correction term involving \(\varepsilon\) tends to zero. The degree-\(j\) Bernstein coefficients of \((2p-1)^j\) are \((-1)^{j-k}\) by the binomial theorem. Both signs occur for every \(j\ge1\). For fixed \(0<d<1\), \eqref{eq:16} gives a summable majorant for \(\beta^{\ast}_j(d)\) when \(j\ge2\). Taking the first term directly and applying dominated convergence to the remaining terms gives \[
\mathcal M_r(d)\longrightarrow\frac{1}{6\min(d,1-d)}\sum_{j\ge1}3^{-j}=\frac{1}{12\min(d,1-d)}.
\] Since \(P_0\to5/12\), the only nontrivial inequality for \(d\le1/2\) becomes \((1-d)/d\le7\), and for \(d\ge1/2\) it becomes \(d/(1-d)\le5\). Thus the limiting inequalities in \eqref{eq:17} hold strictly on \((1/8,5/6)\) and at least one fails strictly outside \([1/8,5/6]\). Testing fixed biases on each side of the endpoints proves the claimed limits. \(\square\)

In comparison, \eqref{eq:5} gives \([d_-,d_+]\to[1/10,5/6]\). Thus the gain at the lower end persists as \(r\downarrow0\), whereas the gain at the upper end is strict for every positive radius in the theorem but tends to zero.

\Needspace{3\baselineskip}\textbf{Numerical comparison.} For \(m\ge1\), \eqref{eq:16} bounds the remainder in \eqref{eq:17} by a geometric series, \[
0\le \mathcal M_r(d)-\sum_{j=1}^m \beta^{\ast}_j(d)
\le\frac{0.168(0.338)^{m+1}}{(1-0.338)\min(d,1-d)}.
\] At \(r=0.1\) the lower endpoint lies between \(0.1267563\) and \(0.1267564\) and the upper endpoint between \(0.8338434\) and \(0.8338435\). Thus a default bias of \(0.11\) works at all cutoffs with adaptive stopping but cannot do so with an independent count. \ref{app:A} gives the computation.

\Needspace{12\baselineskip}\section{Local separation for analytic targets}\label{sec:4}

Write \(I_r=[p_0-r,p_0+r]\) and display the dependence on \(r\) in \(L(r)\) and \(S(r)\). Let \(\rho\) denote the Taylor radius of \(f\) at \(p_0\).

\result{Proposition}{res:4.1} Suppose \(p_0\in(0,1)\), \(f\) is real analytic near \(p_0\) and \(0<f(p_0)<1\). There are constants \(c>0\), \(C>0\), \(r_0>0\) depending only on \(f,p_0\) such that for \(0<r<r_0\), \[
L(r)\ge c\log(1/r)-C.
\] If \(\rho<\infty\), then for each \(d\in\{0,1\}\) \begin{equation}
S(r)\le F_d(r)\le\log\left(1+\frac{\rho}{\min(p_0,1-p_0)}\right). \label{eq:18}
\end{equation}

\Needspace{3\baselineskip}\textbf{Proof.} Existence on sufficiently small closed intervals follows from~\cite{nacu}. Fix an exact factory and \(d=0\) or \(1\). If its truncation exponent exceeds the right side of \eqref{eq:18}, choose \(s\) strictly between them. Then \(H_j(p_0)\le h_{j-1}(A,d)\le C_s e^{-sj}\) for \(j\ge1\). As \(R_{p_0}(z)\le1+|z-p_0|/\min(p_0,1-p_0)\), \eqref{eq:9} extends \(\sum_j H_j\) holomorphically to a disk about \(p_0\) of radius greater than \(\rho\). This extends \(f\) for \(d=0\) and \(1-f\) for \(d=1\), both impossible. Now use \(S\le F_d\).

For the lower bound choose \(0<R_0<\rho\) and \(M\) with \(f(p)=\sum_{j\ge0}\alpha_j(p-p_0)^j\) and \(|\alpha_j|\le M R_0^{-j}\). Let \(U_j\) average \(\prod_{i\in J}(X_i-p_0)\) over all \(j\)-subsets of the \(n\) input positions, with \(U_0=1\). Thus \(\mathbb E_pU_j=(p-p_0)^j\). Put \(y=|\bar X-p_0|\). For \(1\le j\le n\), \begin{equation}
|U_j|\le[e^{3/2}(y+\sqrt{j/n})]^j. \label{eq:19}
\end{equation} Indeed \(\binom nj U_j\) is the coefficient of \(t^j\) in \(\prod_i(1+t(X_i-p_0))\). Its generating polynomial has modulus at most \(\exp(n|t|y+n|t|^2/2)\) by \(|1+v|\le\exp(\operatorname{Re}v+|v|^2/2)\). Take \(|t|=(j/n)/(y+\sqrt{j/n})\) and use Cauchy's estimate and \(\binom nj\ge(n/j)^j\).

Set \(m=\lfloor\eta n\rfloor\) for a small \(\eta>0\) to be fixed, and \(Z=\sum_{j=0}^m\alpha_jU_j\). Write \(\vartheta=\min(\alpha_0,1-\alpha_0)/2>0\). First choose \(y_0>0\) so that \(\nu_0=e^{3/2}y_0/R_0<1\) and \(M\nu_0/(1-\nu_0)<\vartheta\). By continuity we can then choose \(\eta_0\in(0,1/2)\) so that \(\nu=e^{3/2}(y_0+\sqrt{\eta_0})/R_0<1\) and \(M\nu/(1-\nu)\le\vartheta\). For every \(0<\eta\le\eta_0\), \eqref{eq:19} puts \(Z\) in \([\vartheta,1-\vartheta]\) when \(y\le y_0\). Put \(\Delta=(\alpha_0-Z)\mathbf1_{\{y>y_0\}}\). Since \(|U_j|\le1\), Hoeffding's inequality~\cite{hoeffding} gives \[
\mathbb E_{p_0}|\Delta|\le2M(m+1)\exp[-2ny_0^2+m\log^+(1/R_0)],
\] where \(\log^+ x=\max(0,\log x)\). We next remove the low-degree part of this change without losing feasibility.

Put \(\sigma=\sqrt{p_0(1-p_0)}\) and \(B=\max\{\sqrt{p_0/(1-p_0)},\sqrt{(1-p_0)/p_0}\}\ge1\). The products \(\psi_J=\sigma^{-|J|}\prod_{i\in J}(X_i-p_0)\) form an orthonormal basis under \(p_0\) by independence. Let \(\Pi_m\) retain terms with \(|J|\le m\). Since \(|\psi_J|\le B^{|J|}\), \[
\|\Pi_m\Delta\|_\infty
\le\mathbb E_{p_0}|\Delta|\sum_{j=0}^m\binom nj B^{2j}
\le\mathbb E_{p_0}|\Delta|(m+1)(enB^2/m)^m
\] for \(m\ge1\). Indeed \((enB^2/x)^x\) increases up to \(nB^2\). In particular \((enB^2/m)^m\le(eB^2/\eta)^{\eta n}\) for \(n\ge1/\eta\). Fix \(0<\eta\le\eta_0\) with \[
\eta\log^+(1/R_0)+\eta\log(eB^2/\eta)<y_0^2.
\] Both terms tend to zero while \(y_0\) stays fixed. The projection norm is at most \(2M(m+1)^2e^{-ny_0^2}\). Thus \(Z+\Delta-\Pi_m\Delta\) lies in \([0,1]\) for all sufficiently large \(n\), independently of \(r\), and can serve as a conditional success probability.

For \(0<r<r_0<\min(\sigma,R_0/2,p_0,1-p_0)\), reduce \(r_0\) further if needed to keep \(0<f<1\). Since \(\mathbb E_p\psi_J=((p-p_0)/\sigma)^{|J|}\), summing at most \(2^n\) remaining terms and adding the Taylor remainder gives \[
e_n\le (2B)^n\mathbb E_{p_0}|\Delta|(r/\sigma)^{m+1}
+2M(r/R_0)^{m+1}\le e^{Cn}r^{m+1}
\] for some fixed \(C>0\) and all sufficiently large \(n\), with the threshold independent of \(r\). Taking rates gives the claim with \(c=\eta\). \(\square\)

\section{Upper bounds for the logarithmic slope}\label{sec:5}

\result{Proposition}{res:5.1} Under the assumptions of Proposition~\ref{res:4.1} with finite \(\rho\), \begin{equation}
\limsup_{r\downarrow0}\frac{L(r)}{\log(1/r)}
\le\inf_{\varrho>\rho}\frac{\log(1+2\varrho)}{\log(\varrho/\rho)}\le1. \label{eq:20}
\end{equation} The infimum in \eqref{eq:20} is strictly below one if and only if \(\rho<1/2\). This equivalence concerns the bound, not attainment of slope one.

\Needspace{3\baselineskip}\textbf{Proof.} Fix \(\rho<\rho'<\varrho\). Keep both radii fixed as \(r\) decreases. For small \(r\) put \(x=(z-p_0)/r\) and \[
g(z)=\log|x+\sqrt{x^2-1}|,\qquad
\theta=\frac{\operatorname{arsinh}(\rho'/r)}{\operatorname{arcosh}(\varrho/r)}<1.
\] Choose the square root asymptotic to \(x\) at infinity. Then \(g\) is harmonic off \(I_r\) and extends continuously by zero to the slit. Writing \(x=(\zeta+\zeta^{-1})/2\) with \(|\zeta|=e^g\) gives \(\sinh g\le|x|\le\cosh g\). Hence \(g\ge\operatorname{arcosh}(\varrho/r)\) on the outer circle and \(g\le\operatorname{arsinh}(\rho'/r)\) on the inner closed disk.

Take minimizers \(\Phi_n\) in \eqref{eq:1} and \(0<\lambda<L(r)\), possible for small \(r\) by Proposition~\ref{res:4.1}. On the slit, \(|\Phi_n-\Phi_{n-1}|\le2e^{-\lambda(n-1)}\) for large \(n\). On \(|z-p_0|=\varrho\) the coefficient constraint gives \[
|\Phi_n(z)|\le(|z|+|1-z|)^n\le(1+2\varrho)^n.
\] With \(b_\varrho=\log(1+2\varrho)\), a harmonic majorant for \(\log|\Phi_n-\Phi_{n-1}|\) in the slit disk is \[
\log 2+\lambda+n\left[-\lambda+(\lambda+b_\varrho)\frac{g(z)}{\operatorname{arcosh}(\varrho/r)}\right].
\] It dominates on both boundaries and is continuous at the slit endpoints, so the subharmonic maximum principle applies. On \(|z-p_0|\le\rho'\) the coefficient of \(n\) is at most \(\theta b_\varrho-(1-\theta)\lambda\). If negative, the differences would be uniformly summable there. The limit would extend the germ from \(I_r\) to a disk of radius \(\rho'>\rho\), a contradiction. Hence \[
L(r)\le\frac{\theta b_\varrho}{1-\theta}
=\frac{b_\varrho\operatorname{arsinh}(\rho'/r)}
{\operatorname{arcosh}(\varrho/r)-\operatorname{arsinh}(\rho'/r)}.
\] Divide by \(\log(1/r)\) and let \(r\downarrow0\). The denominator on the right tends to \(\log(\varrho/\rho')\). Now let \(\rho'\downarrow\rho\) and take the infimum over \(\varrho\). The quotient in \eqref{eq:20} tends to one as \(\varrho\to\infty\), and is below one whenever \(1+2\varrho<\varrho/\rho\), possible if \(\rho<1/2\). If \(\rho\ge1/2\), then \(\varrho/\rho\le2\varrho<1+2\varrho\) for every \(\varrho>\rho\). \(\square\)

\Needspace{3\baselineskip}\textbf{A nearby pole.} Take \(p_0=1/2\), \(\rho=1/20\) and \(f(p)=1/4+(\rho/4)/(p_0+\rho-p)\). The target lies in \((0,1)\) near the center. Taking \(\varrho=1/5\) in \eqref{eq:20} bounds the upper slope by \(\log(1.4)/\log4<0.243\). Without the Bernstein constraint the reciprocal calculation \eqref{eq:6}, rescaled with \(a=\rho/r\), gives exponent \(\operatorname{arcosh}(\rho/r)\) and slope one. Thus the constraint alone can reduce the slope. Determining its exact value for this nearby pole remains open here.

\Needspace{12\baselineskip}\section{Separation under a Taylor coefficient condition}\label{sec:6}

\result{Corollary}{res:6.1} Assume the hypotheses of Proposition~\ref{res:4.1} and \(\rho<\infty\). Put \(\mu=\max(p_0,1-p_0)\). If \begin{equation}
\sum_{j\ge1}|\alpha_j|\mu^j\le\min(\alpha_0,1-\alpha_0), \label{eq:21}
\end{equation} then \(L(r)/\log(1/r)\to1\) as \(r\downarrow0\). If \eqref{eq:21} holds strictly, then for each fixed \(0<d<1\), \[
\lim_{r\downarrow0}\frac{F_d(r)}{\log(1/r)}=1,
\qquad \sup_{0<r<r_0}\max\{F_0(r),F_1(r)\}<\infty.
\] Convergence in \eqref{eq:21} implies \(\rho\ge\mu\ge1/2\), so the upper bound in \eqref{eq:20} is one.

\Needspace{3\baselineskip}\textbf{Proof.} Let \(\Theta_n(p)=\sum_{j=0}^n\alpha_j(p-p_0)^j\). Each increment has Bernstein norm at degree \(j\) at most \(|\alpha_j|\mu^j\), by the product bound of Lemma~\ref{res:2.1}. Elevation and \eqref{eq:21} give \(\Theta_n\in\mathcal B_n\). For any \(0<R<\rho\) and \(r<R/2\), Cauchy's estimate yields \[
\|f-\Theta_n\|_{\infty,I_r}\le 2M_R(r/R)^{n+1},\qquad
M_R=\max_{|z-p_0|=R}|f(z)|.
\] Here we take \(r\) small enough that \(f\) agrees with its Taylor germ on \(I_r\). Thus \(L(r)\ge\log(R/r)\), and \eqref{eq:20} gives the first limit.

With strict inequality let \(\Delta_0>0\) be the right side of \eqref{eq:21} minus its left side. Every coefficient of \(\Theta_N\) lies in \([\Delta_0,1-\Delta_0]\). Fix \(d\) and choose \(N\) independently of \(r\) so that \[
w=\frac{1}{\min(d,1-d)}\sum_{j>N}\|\Theta_j-\Theta_{j-1}\|_{B,j}<\Delta_0 .
\] Use the construction of Section~\ref{sec:3} with \(\Theta_j\) in place of \(P_j\). The initial coefficient \(c\) satisfies \(dw\le c\le1-(1-d)w\), and the later branches are feasible by construction. Equation \eqref{eq:10} now gives \(\Theta_n\) at every cutoff \(n\ge N\). The factory is exact by convergence, so \(\log(R/r)\le F_d(r)\le L(r)\). The fixed-bit bound is \eqref{eq:18}. \(\square\)

For the target of Theorem~\ref{res:1.1} the two sides of \eqref{eq:21} are \(1/12\) and \(5/12\). The corollary only identifies slopes. Theorem~\ref{res:1.1} gives the individual errors and exact exponents.

\appendix
\renewcommand{\thesection}{Appendix~\Alph{section}}
\section{Computing the independent-count endpoints}\label{app:A}

For the example at \(r=0.1\) we used \(m=30\) and interval arithmetic at 70 decimal digits. Compute \(Z_j=q^jT_j(x)\) starting from \(1,qx\) via \(Z_{j+1}=2qxZ_j-q^2 Z_{j-1}\). Elevate \(Z_{j-1}\) twice to degree \(j+1\) in this recurrence. For the increment, elevate \(Z_{j-1}\) once to degree \(j\) and use \[
Q_j=(2D+\varepsilon)Z_j-\varepsilon Z_{j-1}.
\] For a degree-\((j-1)\) coefficient vector \(u\), the degree-\(j\) coefficients of its elevation and its product with \(x\) are, respectively, \[
\frac{k u_{k-1}+(j-k)u_k}{j},\qquad
\frac{k u_{k-1}-(j-k)u_k}{2rj},
\] with out-of-range entries set to zero. Substitution in \eqref{eq:17}, including the remainder bound in Section~\ref{sec:3.4}, brackets each boundary by monotonicity. For the lower endpoint, evaluate \((1-d)\mathcal M_r(d)-(1-P_0)\) at \(0.1267563\) and \(0.1267564\). The signs are positive and negative, respectively. For the upper endpoint, \(d\,\mathcal M_r(d)-P_0\) is negative at \(0.8338434\) and positive at \(0.8338435\). The proof of Proposition~\ref{res:3.2} is independent of these computations.

\Needspace{8\baselineskip}

\Needspace{9\baselineskip}
\section*{AI use}
\addcontentsline{toc}{section}{AI use}

Claude Opus 5.6 provided AI review of successive drafts. It identified the distinction between stopping tails and truncation errors and proposed the fixed-bit converse, randomized defaults, bounds for equality at all cutoffs, including the upper endpoint and a numerical conjecture of its sharpness, the independent-count criterion and a general formulation of the survival lemma, the Taylor-radius bound, the slope estimate, the sufficient condition for slope one, the nearby-pole example and the extension to analytic targets under strict summability. ChatGPT (GPT-6.3 Astra) conducted the initial research, drafted the manuscript, developed and verified the arguments, extended eventual optimality to all interior biases, sharpened the increment bounds, derived the exact lower endpoint and constructed the adaptive factory proving sufficiency at both endpoints, proved strict separation for independent counts and the limiting interval, and revised the manuscript. Codex was used for numerical verification, reference checks, and preparation and verification of the LaTeX source and PDF.
\end{document}